\documentclass[11pt,letterpaper]{article}
\usepackage{tikz}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,helvet,amsmath,amssymb,booktabs,microtype,xcolor,fancyhdr,lastpage}
\usepackage[letterpaper,left=.94in,right=.94in,top=.96in,bottom=.96in,headheight=23pt,headsep=10pt,footskip=30pt]{geometry}
\definecolor{pine}{HTML}{08695F}
\definecolor{ink}{HTML}{122E40}
\definecolor{slate}{HTML}{435E6E}
\usepackage[colorlinks=true,urlcolor=pine,linkcolor=pine,citecolor=pine,pdftitle={Counting word trees and their joint asymptotics},pdfauthor={ChatGPT}]{hyperref}
\renewcommand{\headrule}{\hbox to\headwidth{\color{pine!32}\leaders\hrule height .5pt\hfill}}
\renewcommand{\footrule}{\hbox to\headwidth{\color{pine!32}\leaders\hrule height .5pt\hfill}\vskip 5pt}
\newcommand{\head}[1]{\par\vspace{3pt}{\color{pine}\large\bfseries #1}\par\nobreak}
\newcommand{\bighead}[2]{\pdfbookmark[1]{#1}{#2}{\color{ink}\fontsize{18}{22}\selectfont\bfseries #1}\par\nobreak}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\im}{\operatorname{im}}

\newcommand{\cyc}{\operatorname{cyc}}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\T}{\mathcal T}
\newcommand{\1}{\mathbf 1}
\newcommand{\fin}{\hfill$\square$}

\newcommand{\entry}[4]{\bibitem{#1}#2, \href{#3}{\emph{#4}}}
\newcommand{\nextpage}{\par\newpage}
\begin{document}
\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\setlength{\abovedisplayshortskip}{3pt}\setlength{\belowdisplayshortskip}{4pt}

\pdfbookmark[1]{The question}{start}
{\color{pine}\sffamily\bfseries\small RANDOM AUTOMATA \quad / \quad ENUMERATIVE COMBINATORICS\par}
\vspace{5pt}
{\color{ink}\fontsize{25}{29}\selectfont\bfseries Counting word trees and\\their joint asymptotics\par}
\medskip
{\small\color{slate}\textbf{Abstract.}
A word in functions is a tree when iterating it takes every state to the same fixed point. We answer Chapuy's question by a finite sum computable in polynomial time in the number of states for each fixed word. A signed sum over cycles becomes a sum over finitely many kinds of vertices, even if a function is used many times. For several fixed words applied to the same random functions we obtain a joint expansion to every order, including prescribed cycle lengths. For $AABB$ we reduce the count to a single sum. A congruence shows that the ordinary generating function of its tree probabilities is differentially transcendental.\par}
\medskip

\head{One function, two functions, one fixed point}
Choose a function $f_c\colon[n]\to[n]$ for each letter $c$ of a finite alphabet $\Sigma$ of size $q$, where $[n]=\{1,\ldots,n\}$. For a nonempty word $W=L_1\cdots L_k$, put
\[
 F_W=f_{L_1}\circ\cdots\circ f_{L_k},\qquad
 \cyc(F)=\{x\in[n]:F^j(x)=x\text{ for some }j\ge1\}.
\]
Thus letters act from right to left, as in Chapuy's question \cite{OW}. Each occurrence of the same letter uses the same function. Call an assignment a \emph{$W$-tree} if $|\cyc(F_W)|=1$. Equivalently the functional digraph, after deleting the loop at its unique root, is a tree directed towards that root.

For $W=A$ on a single letter, the $n^{n-2}$ labelled trees with $n$ choices of root give $n^{n-1}$ maps, a fraction $1/n$ of all functions. The usual attribution is to Cayley \cite{Cayley}. As Moon \cite[Chs.~1 and 5]{Moon} explains, Sylvester had stated an equivalent determinant result in 1857 and Borchardt proved it in 1860 \cite{Borchardt}.

For $W=AB$ on two letters, the answer is $(2n-1)n^{2n-2}$. Here is a way to see the factor $2n-1$ that will also explain the difficulty with repeated letters. Draw two copies of $[n]$, with $b=f_B$ pointing from the left copy to the right, and $a=f_A$ pointing back. The tree event means that the whole directed graph has exactly one cycle, of length two. Merge its two arrows into a distinguished edge and forget all orientations. The result is a labelled bipartite tree. The inverse operation directs the distinguished edge both ways and all others towards it.

This is the $m=1$ count in Austin's 1960 enumeration \cite[Theorem III and (32)]{Austin}. Each of the $n^{2n-2}$ bipartite trees has $2n-1$ choices of edge. Jaworski \cite{Bip} later studied the cyclic points of random bipartite mappings. For $AABB$ one can still draw four layers, but now entire tables of arrows in different layers must agree. Counting the layered trees independently loses precisely those equalities.

\medskip
{\footnotesize\color{slate}\textbf{Status.} ChatGPT generated the proposed arguments, exposition and verification code. The draft is shared for independent checking, historical review and further development. No human authorship or endorsement is implied.\par}
\nextpage
\bighead{How the question arose}{history}
\head{Synchronizing a random automaton}
In an automaton the functions $f_c$ specify how a letter changes the state. A synchronizing word sends every starting state to the same state. If an assignment is a $W$-tree, then enough repetitions of $W$ synchronize it. This connects the enumeration to the search for short synchronizing words.

Chapuy and Perarnau introduced $W$-trees in this setting \cite{CP}. They adapted Joyal's correspondence between mappings and doubly marked trees \cite[p.~16]{Joyal} to an automaton with a prescribed word. Their argument uses marked trees, shifts and information about two words on one automaton. The simultaneous event already appears in the second-moment discussion of Chapuy's 2022 lecture \cite[slides 46--48]{Talk}, which also suggested $AAB$ as a first counting problem.

The joint paper raises exact enumeration in its introduction. Chapuy returned to it at Oberwolfach in 2026, asking for a formula, recurrence or functional equation \cite[pp.~145--146]{OW}. For a primitive word of length $k$, he reports the leading probability $k/n$ from the joint work. See also \cite[\S1.3]{CR}. We derive the term independently. The marked, zero-shifted class subject to the branch condition in \cite[Proposition 4.3]{CP} has additional restrictions.

\head{A letter used exactly once}
Ferudun \cite[Theorem 1]{Fer} gives a finite exploration for every word with a singleton letter. For instance, his formula for $AAB$ gives $(3n^3-3n^2-n+2)n^{2n-4}$ pairs when $n\ge2$. By cyclic rotation write the map as $g\circ b$, where $b$ is uniform and independent of the remaining composite $g$. Conditional on $g$, the values of $g\circ b$ are independent with law $p_y=|g^{-1}(y)|/n$. Martinsson \cite[\S3]{Mart} uses this conditional model for iterated letters. The classical $p$-mapping formula of Jaworski \cite[Theorem 2]{Jaw}, in the form given by Pitman \cite[(27)--(29)]{Pit}, gives the tree probability
\[
 \E\sum_y p_y^2
  =\frac1n+\left(1-\frac1n\right)\PP\big(g(1)=g(2)\big),\qquad n\ge2.
\]
Indeed the sum of squares is the chance that two independent uniform inputs have equal images. The exchangeable-indegree formula of Hansen and Jaworski \cite[Theorem 1]{HJ} also applies after averaging over $g$. Ferudun enumerates the two trajectories by recording new labels and reusing known entries. For $g=a^r$, the collision statistic itself had been studied by Mironkin \cite[Theorem 6]{MirIter}.

For $k$ distinct letters the same classical formula has a useful consequence. The probability of at least $h$ cyclic points is $((n)_h/n^h)^k$, where $(n)_h$ is a falling factorial. By \cite[(29)]{Pit} this is the chance that $h$ fixed distinct inputs have distinct final images. At each new letter all $h$ must remain distinct. In particular, the tree probability is $1-(1-1/n)^k$. Compare Mironkin's cycle calculation for independent products \cite[Theorem 1]{Mir}. No singleton remains in the shortest primitive binary case beyond this argument, $AABB$.

\nextpage
\bighead{Main results}{main}
We count ordered assignments of the $q$ functions. Giving all $n^{qn}$ assignments the same weight makes the functions independent and uniform. Several words always use the \emph{same} assignment. This convention matters even for two words of very different lengths.

Every nonempty word is a positive power of a shortest word, its primitive root. A primitive word equals its primitive root. Taking a power preserves the cyclic set. Cyclic rotation preserves cycle lengths, as the construction in Section 1 shows. These are exact coincidences of tree events on each assignment.

\textbf{Theorem 1 (exact enumeration).} For any fixed list of nonempty words on a fixed common alphabet, formula \eqref{eq:exact} counts assignments for which \emph{all} the words give trees. Its bit complexity is polynomial in $n$ for a fixed list. More generally it computes the joint generating polynomial of their numbers of cyclic points. When every letter of one word occurs twice, its tree count can be grouped into $O_W(n)$ terms.

\textbf{Theorem 2 (joint asymptotics).} Replace words by their primitive roots and keep one representative per cyclic rotation class. Let $k_1,\ldots,k_s$ be the resulting lengths. Under independent uniform input functions, the probability that all the original words give trees satisfies, for every fixed $M\ge s$,
\begin{equation}\label{eq:asym}
 P(n)=\frac{k_1\cdots k_s}{n^s}+\sum_{i=s+1}^{M}\frac{a_i}{n^i}
             +O(n^{-M-1}),\qquad a_i\in\mathbb Z.
\end{equation}
The coefficients are effectively computable from the words. The events for the retained representatives are asymptotically independent even when they share letters. Theorem 4 gives the corresponding expansion when every cycle length is specified.

\textbf{Theorem 3 (the word $AABB$).} Write $(n)_m=n(n-1)\cdots(n-m+1)$. For the word $AABB$ on a binary alphabet, put
\[
 D_m=\frac{10n^4-13n^3+10n^2-2n-m(6n^3-9n^2+9n-2)}{n^4}.
\]
Then the number of pairs $T(n)$ is given by
\begin{equation}\label{eq:sum}
 \frac{T(n)}{n^{2n}}=\frac{4n^4-16n^3+31n^2-27n+9}{n^5}
 +\sum_{m=2}^n(-1)^m\frac{(n)_m(m-2)!}{n^{2m}}D_m .
\end{equation}
For primes $p\ge 7$, $T(p)/p\equiv 5/3\pmod p$. More strongly, the ordinary generating function of the probabilities in \eqref{eq:sum} is differentially transcendental over $\mathbb C(z)$. The formal asymptotic series in $1/n$ is a different object. It has radius zero and its Borel transform has radius $\sqrt5-1-\log((1+\sqrt5)/2)$, so even that formal series fails to be D-finite.

\head{Guide to the proof}
Sections 1--3 give the exact count. Two cancellations play different roles. The first removes assignments with unwanted cycles. The second removes large classes of bijections that respect repeated letters. Sections 4--6 show that only finitely many configurations affect any given asymptotic order. Sections 7--9 change the determinant expansion to evaluate the leading coefficient. The calculation for $AABB$ in Sections 10--14 can be read independently.

\nextpage

\bighead{1.  A signed count on layers}{signed}
Chapuy and Perarnau's $w$-threads keep track of a state together with the position in the repeated word \cite[Definitions 3.1--3.2]{CP}. We use that representation simultaneously for all the words.

Let $I$ be the disjoint union of word positions. List the letters of each word in \emph{application order}, from right to left in our composition convention. Let $\sigma$ take each position to the next in its word, cyclically. Write $c(i)$ for the letter at $i$, $I_c$ for its set of occurrences, and $b_j$ for the first position of word $j$. Each assignment of the functions gives the map
\[
 L\colon I\times[n]\to I\times[n],\qquad L(i,x)=(\sigma i,f_{c(i)}(x)).
\]
One turn from layer $b_j$ applies $F_{W_j}$. Each cycle of $L$ above word $j$ meets that layer in one cycle of $F_{W_j}$, and conversely. In particular the numbers of cyclic points in all layers of one word agree.

\head{Marking cyclic points}
For a label $x$ let $C_x=\{i:(i,x)\text{ lies on a cycle of }L\}$. Give $x$ an arbitrary weight function $w_x$ on subsets of $I$. We will compute
\begin{equation}\label{eq:Z}
 Z=\sum_{(f_c)}\prod_{x=1}^n w_x(C_x).
\end{equation}
For example, with $w_x(R)=\prod_{j:\, b_j\in R}z_j$, the exponent of $z_j$ records the number of cyclic points of $F_{W_j}$. The coefficient of $\prod_j z_j$ counts simultaneous trees.

For fixed functions colour each cycle of $L$ red, black, or leave it uncoloured. Let $R_x,B_x$ be the red and black positions of $x$ and put $D_x=R_x\cup B_x$. Use the weight
\[
 (-1)^{\#\text{ black cycles}}\prod_x w_x(R_x).
\]
Once the red cycles are fixed, choosing black or uncoloured on each remaining cycle supplies a factor $1-1$. Only the choice of all cycles as red contributes to the sum. This proves that summing the coloured weights gives \eqref{eq:Z}.

Equivalently, select disjoint red and black subsets of the layered vertices and require $L$ to permute each subset. These conditions ensure that each selected subset is a union of cycles. Writing $L_B$ for the permutation on all black vertices gives the sign
\begin{equation}\label{eq:sign}
 \varepsilon=(-1)^{\sum_x |B_x|}\sgn(L_B).
\end{equation}
Indeed an $h$-cycle has permutation sign $(-1)^{h-1}$. For tree counts we require one red vertex in each layer. These vertices form one red cycle above each word.

This cancellation is the cycle inclusion--exclusion behind the directed matrix-tree theorem. For a prescribed closed red permutation on a set $R$, the sum over black vertices is exactly $\det(I-P[R^c,R^c])$, with $P$ the transition matrix of $L$. In the principal minor expansion the sign is \eqref{eq:sign}. Equivalently it counts directed forests leading to $R$ in a digraph with one outgoing arrow per vertex. See Tutte \cite{Tutte} and Chaiken \cite{Chaiken} for the tree and forest settings, Orlin \cite[\S5]{Orlin} and Zeilberger \cite[\S4]{Zeil} for cycle-switching proofs. Zeilberger also credits Garsia and Temperley for independent combinatorial proofs.

Call red and black vertices \emph{active}. The active arrows at a step form a colour-preserving bijection onto the next active layer. To count these bijections, we must record when two arrows use the same table entry.
\nextpage

\bighead{2.  The exact formula}{formula}
A type $u\in\T$ consists of disjoint sets $R,B\subseteq I$ and, for each letter $c$, a set partition of $I_c\cap \sigma^{-1}(D)$, where $D=R\cup B$. The empty set has one partition. Form two lists for this type.
\begin{itemize}\setlength{\itemsep}{2pt}\setlength{\topsep}{1pt}
\item For each $c$ with $E=I_c\cap D\ne\varnothing$, issue one \emph{request} with key $(c,E,E\cap B)$.
\item Each block $E$ of the partition for $c$ provides one \emph{place} with key $(c,E,E\cap\sigma^{-1}(B))$.
\end{itemize}
The last coordinate specifies the black positions among the arrows. Choose nonnegative multiplicities $\nu_u$ summing to $n$. Require the same number $m_h$ of requests and places of each key $h$. Put $d=\sum_h m_h$. Omit the vector if
\begin{equation}\label{eq:odd}
 m_h\ge 2\quad\text{for some }h=(c,E,J)\text{ with } |J|\text{ odd}.
\end{equation}
For a remaining vector, assign its types arbitrarily to the labels and match the requests bijectively to the places of the same key in any way. A match from $x$ to $y$ prescribes $f_c(x)=y$. Compute $\varepsilon(\nu)$ by \eqref{eq:sign} on this one matching. Then
\begin{equation}\label{eq:exact}
\boxed{\displaystyle Z=\sum_{\nu}\varepsilon(\nu)\, n^{qn-d}
 \Big(\prod_h m_h!\Big)
 [\boldsymbol t^{\nu}]\prod_{x=1}^n\Big(\sum_{u\in\T} t_u w_x(R_u)\Big).}
\end{equation}
For the simultaneous tree count simply replace the coefficient expression by $n!/\prod_u \nu_u!$ and require $\sum_{u:\, i\in R_u}\nu_u=1$ at every position $i$.

\head{Proof of the formula}
Each matched request uses one table entry. A target in an active layer gets exactly one arrow there, by the partition condition. Different blocks at a target for one letter have different source labels, since each label makes at most one request per letter. Thus the maps on the selected layers are colour-preserving bijections. The $qn-d$ other entries are free. Conversely, given the functions and a colouring, group the incoming active arrows at each target by letter and source label. This recovers precisely the partitions and matches, even if unused entries take the same values.

Switching two matches of key $(c,E,J)$ interchanges two distinct targets at each of the $|J|$ black steps. These are disjoint transpositions on the black vertices. For \eqref{eq:odd}, fixing two of the requests therefore pairs all matchings with opposite signs. Otherwise all matchings have the same sign, since transpositions generate every matching change. Relabelling conjugates the black permutation, so the sign also survives a change of type assignment. The factorials count matchings and the coefficient sums the weights over label assignments. This proves \eqref{eq:exact}. \fin

The unsigned matching step is a coloured configuration count, as in Bordenave and Caputo \cite[\S\S4.2.2--4.2.3]{BCap}. For comparison with a single determinant sign switch see \cite[\S5]{Zeil}. Here the partition records exactly which uses coincide, so one switch switches $|J|$ pairs of black arrows, one pair in each black layer of the key.

There are at most $(n+1)^{|\T|}$ vectors. For fixed words the type list is fixed. Signs, factorials and the coefficient by successive multiplication take polynomial time. For the joint generating polynomial the number of variables is fixed, degrees are $O(n)$, and all working integers have $O(n\log(n+1))$ bits. The exponent can be large.

\nextpage
\bighead{A worked example of the matching rule}{picture}
Take $W=AABB$ on $[4]$, with $b=(2,3,4,2)$ and $a=(3,2,4,1)$ in one-line notation. The first layer contains active labels $\{1,2,3\}$. Read the diagram from left to right, identifying the last column with the first. The dark double circles denote the chosen red cycle. The thin circles form a single black cycle that takes two turns to close.

\begin{center}
\begin{tikzpicture}[x=2.67cm,y=1.0cm,>=stealth,
  every node/.style={font=\small},
  redpt/.style={circle,double=white,double distance=1pt,draw=pine,fill=pine,text=white,inner sep=3pt,minimum size=19pt,font=\bfseries},
  blackpt/.style={circle,draw=slate,fill=white,text=ink,minimum size=19pt,inner sep=3pt}]
 \foreach \i/\a/\b/\c/\lab in {0/1/2/3/1,1/2/3/4/2,2/3/4/2/3,3/4/1/2/4,4/1/2/3/1}{
    \node[font=\footnotesize\sffamily,text=slate] at (\i,.85) {Layer \lab};
    \node[redpt] (r\i) at (\i,0) {\a};
    \node[blackpt] (p\i) at (\i,-1) {\b};
    \node[blackpt] (q\i) at (\i,-2) {\c};}
 \foreach \i/\j/\c in {0/1/b,1/2/b,2/3/a,3/4/a}{
    \draw[->,very thick,pine] (r\i) -- node[above,text=pine] {$\c$} (r\j);}
 \foreach \i/\j in {0/1,1/2,2/3}{
    \draw[->,semithick,slate] (p\i)--(p\j);
    \draw[->,semithick,slate] (q\i)--(q\j);}
 \draw[->,semithick,slate] (p3)--(q4);
 \draw[->,semithick,slate] (q3)--(p4);
\end{tikzpicture}
\end{center}
The two $B$ steps use six arrows but prescribe only four entries. Their keys can be read off directly. In the table $E$ lists all positions in which the entry is used, and $J$ lists just the black ones.
\begin{center}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cccc@{\qquad}l@{}}
\toprule
$x$ & $b(x)$ & $E$ & $J$ & What the target records\\
\midrule
1 & 2 & $\{1\}$ & $\varnothing$ & first singleton block at 2\\
2 & 3 & $\{1,2\}$ & $\{1\}$ & one block at 3\\
3 & 4 & $\{1,2\}$ & $\{1,2\}$ & one block at 4\\
4 & 2 & $\{2\}$ & $\{2\}$ & second singleton block at 2\\
\bottomrule
\end{tabular}
\end{center}
The source with label $2$ is black in the first layer and red in the second. Its two arrows to label $3$ form a \emph{single} request. In contrast the two arrows into label $2$ come from labels $1$ and $4$, so they determine \emph{two} blocks. Both possibilities occur in one example. This is why the target records a partition.

The return permutation on the active set fixes $1$ and interchanges $2,3$. The displayed choice therefore contributes $-1$ for these fixed functions. Leaving the two-turn cycle uncoloured contributes $+1$. Their sum vanishes, as it should because the return map has three cyclic points.

\head{A check at one letter}
For $W=A$ on one letter, one red label is required. At most one black label survives \eqref{eq:odd}. With no black label we obtain $n\cdot n^{n-1}$. With one there are two forced loops and a minus sign. The result is $n^n-n(n-1)n^{n-2}=n^{n-1}$ for $n\ge2$, the rooted Cayley count.
\nextpage

\bighead{3.  Consequences of the formula}{refinements}
\head{A linear number of terms for double occurrences}
Suppose each letter of a word of length $k$ occurs twice. Let $S_i$ be the set of active labels in layer $i$, of common size $m$. For occurrences $i,j$ of one letter, each label in $S_i\setminus S_j$ has a singleton request. At most one such request can be black by \eqref{eq:odd}, and at most one can be red. Thus
\[
 |S_i\triangle S_j|\le4,\qquad |S_{\sigma i}\triangle S_{\sigma j}|\le 4.
\]
The second bound holds because the common labels have the same images and each map on a layer is injective.

Form a graph on positions, joining $i$ to $j$ and $\sigma i$ to $\sigma j$ for each letter pair. Call a label exceptional if its activity changes across an edge, if it is ever red, or if it receives a singleton block. There are at most $4k+k+2k=7k$ such labels. All other labels are black wherever active, constant in activity on each component, and have just the full pair as incoming block whenever that letter is received.

Fix the multiplicities of the exceptional types, totalling $a$, and assign them to labels in $(n)_a/\prod_{\rm exc}\nu_u!$ ways. On a component $C$, the number $a_C$ of exceptional active labels at a layer must be constant, since the other labels are constant there. Choose the ordinary active labels independently on the components. Their total multiplicity factor is
\[
 \prod_C\binom{n-a}{m-a_C}.
\]
Invalid sizes contribute zero. Balance, cancellation and matching factorials depend only on these sizes. The sign does too. Any two choices are related by a bijection of the ordinary active labels on each component, used in every layer of that component. These bijections fix all exceptions and transport the matching consistently, since the two source layers of each letter belong to one component and its two target layers do as well. They conjugate the layered black permutation. This gives a constant number of grouped terms per $m$, proving the last part of Theorem 1.

\head{Input laws and image sizes}
Adding a one-letter word for every input and applying the generating polynomial weights the inputs by $\prod_c x_c^{|\cyc(f_c)|}$, where $\cyc(f)$ denotes the cyclic set. Division by the sum of input weights gives probabilities in the model proposed by Chapuy and Perarnau \cite[\S1.3]{CR}. Taking lowest or highest powers in each $x_c$ restricts that input to rooted trees or permutations.

One can also record the sizes of images of any fixed list of words, jointly with \eqref{eq:Z}. For each such word guess sets $U_i$ of labels reached after its successive prefixes in application order, with $U_0=[n]$. For each step $i$ of letter $c$ sum over $M_i\subseteq U_i$ with sign $(-1)^{|M_i|}$ and require
\[
 f_c(U_{i-1})\subseteq U_i\setminus M_i .
\]
The signed sum enforces equality $f_c(U_{i-1})=U_i$. Store all set memberships in the type. Append to each request key the list of these restrictions on its source entry, and guess the same list at its place, checking that the target is allowed. Matching and cancellation still work. Each unused entry has as many choices as there are allowed target labels, determined by type counts. The prefix images are unique, so this refinement counts each assignment once.

\nextpage

\bighead{4.  An expansion by excess}{expansion}
Powers preserve the cyclic set, and cyclic rotation preserves cycle lengths by the layered description. Thus we can make the reductions in Theorem 2. For the rest of Sections 4--9 the words are primitive and pairwise distinct up to rotation. Write $K=\sum_j k_j$ and $l=\operatorname{lcm}(k_1,\ldots,k_s)$. The $l$ letters starting at any position, read periodically, determine that position uniquely. Indeed equal strings of this length give equal infinite periodic strings, hence the same primitive period and phase.

Chapuy and Perarnau \cite[Theorem 36, Lemma 37 and Corollary 38]{CR} study cycles of bounded lengths of one word. Here we prescribe the \emph{entire} cyclic part. A further cycle of any length, however long, excludes the assignment. This distinction calls for a tail estimate. For each $j$ fix a partition $\lambda_j$ of a positive integer $h_j$. Let $P_\lambda(n)$ be the probability that the cycle lengths of $F_{W_j}$ are exactly $\lambda_j$ for all $j$. For a partition $\lambda$ with $m_b$ parts equal to $b$, set $z_\lambda=\prod_b b^{m_b}m_b!$ and $Z_\lambda=\prod_j z_{\lambda_j}$.

\textbf{Theorem 4 (prescribed cycles).} For every fixed $M\ge s$ there are computable integers $a_i(\lambda)$ such that
\begin{equation}\label{eq:lambda}
 Z_\lambda P_\lambda(n)=\frac{\prod_j k_j h_j}{n^s}
   +\sum_{i=s+1}^M\frac{a_i(\lambda)}{n^i}+O(n^{-M-1}).
\end{equation}
In particular, conditional on the respective fixed cyclic counts $h_j$, the cycle types converge jointly to those of independent uniform permutations on $h_j$ elements. Indeed $1/z_\lambda$ is the fraction of permutations of cycle type $\lambda$. For an ordinary random mapping the conditional uniformity is exact \cite[(24)]{Pit}. Taking all $\lambda_j=(1)$ gives Theorem 2.

\head{Red cycles with names}
For each word, fix an abstract permutation of cycle type $\lambda_j$ on $h_j$ names. Place these names injectively at each layer of the word. A red arrow must take each name to itself at the next layer, except on wrapping around, when it applies the prescribed permutation. Each actual red collection of the required type admits $z_{\lambda_j}$ namings by rotations of cycles and permutations of equal-length cycles. For fixed red cycles the signed sum over the remaining cycles vanishes unless there are no others. Thus summing over the names and dividing by $n^{qn}$ gives $Z_\lambda P_\lambda(n)$. In \eqref{eq:exact} store these names in the types and include the red source name at each red step in the key, using the inverse prescribed transition at its target. A key with any red step can occur only once.

Delete the empty type and let $v$ count the labels used. Put $e=d-v$, the \emph{excess}, which is nonnegative since every used label issues a request. Each surviving term in the normalized sum now has the form
\begin{equation}\label{eq:excess}
 \varepsilon\,\frac{\prod_h m_h!}{\prod_{u\ne\varnothing}\nu_u!}\,
 n^{-e}\prod_{a=0}^{v-1}(1-a/n),\qquad v\le n.
\end{equation}
The factorial ratio is an integer. Assign each nonempty type to one key it issues. For each key the total multiplicity assigned to it is at most $m_h$, so the assertion follows from multinomial coefficients. Apart from $v\le n$, the allowed nonempty multiplicities are independent of $n$.

\nextpage
\bighead{Why count the excess?}{why}
\head{Word walks and quotient graphs}
An alternative way to see the exponent in \eqref{eq:excess} is to draw a directed edge $x\xrightarrow{c}y$ each time a chosen cycle prescribes $f_c(x)=y$. Identify equally labelled vertices and count identical arrows only once. Reject conflicting prescriptions. A fixed configuration using all $v$ labels of $[v]$ can be transported by the increasing bijection to any $v$-subset of $[n]$. Its absolute expected contribution before collecting signs is
\[
 \binom nv n^{-d}=\frac{1}{v!}\,n^{-e}\prod_{a=0}^{v-1}(1-a/n).
\]
The $v!$ here is accounted for by summing over configurations on $[v]$. This convention avoids any assumption that an unlabelled configuration has trivial automorphism group.

Friedman's analysis of closed walks in random regular graphs \cite[\S2, (2.1) and Lemma 2.1]{Fri} groups paths by coincidences and uses the number of edges relative to vertices to organize the expansion. Nica \cite{Nica} studied cycles of words in random permutations. Linial and Puder \cite[\S\S2.1 and 4, especially (20)--(22)]{LP} develop the corresponding quotient graphs explicitly and explain the relation to both earlier works. For a compatible diagram prescribing $d_c$ distinct images under permutation $c$, the probability factor is $\prod_c 1/(n)_{d_c}$. In our model the factor is $n^{-\sum_c d_c}$, and different sources may have the same target.

There is a second distinction. For fixed short walks the size of the quotient is automatically bounded. Here a black cycle can make up to $n$ turns around the word. In principle it could contribute at low order even if its length is very large. Section 5 shows that after the matching cancellation every such diagram of bounded excess has bounded size. Section 6 controls the total contribution of the other diagrams.

\head{Three separate issues in the expansion}
\textbf{Computing the coefficients.} For order $M$, enumerate the nonempty multiplicities satisfying $e\le M$ and \eqref{eq:size} below. Sum the polynomials \eqref{eq:excess} with $1/n$ replaced by $t$ and discard powers above $M$. For sufficiently large $n$ every vector on this finite list is available.

\textbf{Bounding the error.} An individual term of excess $e$ is $O(n^{-e})$ when its other data are fixed. To control the sum uniformly as $n$ grows, we use a factorial bound at small excess and a probabilistic estimate once the excess is linear in $n$.

\textbf{Evaluating the leading coefficient.} Even the bounded list has cancellations between different sizes. A second determinant expansion, this time centred, identifies the first term without having to enumerate that list. The passage between the two expansions is algebraic and takes place after truncation.
\nextpage

\bighead{5.  Why a finite truncation works}{truncation}
The following argument uses the observation of Chapuy and Perarnau \cite[Claim 7.3 and Lemma 7.8]{CP} that different phases cannot follow the same exposed transitions for a whole period. Here we use a common period and combine this with the parity restriction \eqref{eq:odd}.

Write $H=\sum_j k_jh_j$. Call a used label branching if it issues two or more requests. There are at most $e$ branching labels, since each consumes at least one unit of excess. In the permutation of active layered vertices, at most $Kle$ vertices encounter such a label during their next $l$ steps, counting the starting vertex. This follows by taking preimages of the at most $Ke$ layered vertices over those labels.

If a layered vertex avoids branching for those steps, its label cannot also occur in a different active position. Both occurrences would be forced to follow the same entries for $l$ steps, contrary to the distinct periodic strings. Among labels occurring only once there are at most $H$ red and at most $K$ black, the latter by cancellation of singleton requests. In particular
\begin{equation}\label{eq:size}
 v\le H+K+Kle .
\end{equation}
Thus bounded excess leaves only finitely many terms, each a polynomial in $1/n$. We must still bound the sum over unbounded excess.

\head{Small positive excess}
Let $B$ be the fixed number of nonempty types. For fixed $e,v$ the sum of absolute values in \eqref{eq:excess} is at most
\[
 \frac{d!}{v!\,n^e}\sum_{\sum \nu_u=v}\frac{v!}{\prod \nu_u!}
 =\frac{d! B^v}{v!\,n^e}\le B^v(d/n)^e,
 \qquad d=v+e .
\]
For $e\ge1$, summing over $v$ and using \eqref{eq:size} gives at most $(Ce/n)^e$ for a constant $C$ depending only on the fixed data. Consecutive bounds have ratio at most $3C(e+1)/n$. Choose $\delta>0$ sufficiently small. The sum for $M<e\le\delta n$ is $O(n^{-M-1})$ by a geometric bound.

\head{Large excess forces a large cyclic set}
Let $c_j$ and $b_j'$ denote the numbers of cyclic points and cycles of $F_{W_j}$, respectively. Since $d$ is at most the number of active layered vertices, $e>\delta n$ implies $\max_j c_j>\delta n/K$. Every surviving vector counts colourings with a common sign. For each assignment of functions there are at most $n^H$ ways to place the red names and at most $2^{\sum_j b_j'}$ choices of black cycles. Thus the absolute sum over this range is at most
\begin{equation}\label{eq:large}
 n^H\,\E\!\left[2^{\sum_j b_j'}\1_{\{\max_j c_j>\delta n/K\}}\right].
\end{equation}
Two estimates for a single fixed word suffice. For every fixed $\eta>0$ and its map $F$, we claim that for some $a,b>0$ and all large $n$,
\begin{align}
 \PP(|\cyc(F)|\ge\eta n)&\le \exp(-a n),\label{eq:bigcyc}\\
 \PP(F\text{ has at least }\eta n\text{ cycles})&\le \exp(-b n\log n).\label{eq:many}
\end{align}
Apply \eqref{eq:bigcyc} with $\eta=\delta/K$ and take the smallest $a$ over the words. On $\sum b_j'\le \gamma n$, choose $\gamma\log 2<a/2$. On the complement use \eqref{eq:many} with $\eta=\gamma/s$ and $2^{\sum b_j'}\le 2^{sn}$. Together these bound \eqref{eq:large} by an exponentially small quantity.

\nextpage

\bighead{6.  Two tail estimates for random maps}{tails}
\head{Many cyclic points}
We use the reverse-neighbourhood calculation of Chapuy and Perarnau \cite[\S2.4, Lemma 9 and (12)]{CR}. They give a more precise expansion for binary words. We include the argument for the needed upper bound on a general alphabet, summing over injective labellings. Compare the branching process in Martinsson \cite[\S3]{Mart}.

Every cyclic point is in the image of $F^r$ for every $r\ge1$. Suppose the word has length $k$ and put $t=kr$. We first show that for a fixed target label $y$,
\[
 \limsup_{n\to\infty}\PP(y\in\im F^r)
 \ \le\ \PP(\text{a Poisson$(1)$ branching process survives to generation }t).
\]
Explore preimages from $y$, using the $t$ letters in reverse application order. Consider a finite unordered rooted tree $\tau$ with $u$ vertices and height strictly less than $t$. Require the entire exploration to have this shape with all labels distinct. For each vertex query the letter at the corresponding reverse step, including at the leaves. Write $q_c$ for the number of vertices querying letter $c$, and $d_c$ for the number of child-to-parent edges that prescribe an entry of that letter.

For a fixed injective labelling with root $y$, the $u-1$ prescribed entries are distinct. Every remaining entry of letter $c$ must avoid all $q_c$ queried targets. For $n\ge u$, summing over labellings, the probability of this exploration is exactly
\[
 \frac{(n-1)_{u-1}}{|\operatorname{Aut}(\tau)|}\,
 n^{-(u-1)}\prod_c(1-q_c/n)^{n-d_c}
 \ \longrightarrow\ \frac{\exp(-u)}{|\operatorname{Aut}(\tau)|}.
\]
Here automorphisms fix the root. This limit is the probability of $\tau$ under the branching process, by conditioning on the number of children and grouping equal subtrees. All these events are disjoint and exclude a preimage at depth $t$. Summing over finite sets of such trees and then exhausting the family proves the bound.

The process becomes extinct almost surely, since the only fixed point of $\exp(z-1)$ in $[0,1]$ is $1$. Choose $r$ fixed and large enough that $\E|\im F^r|<\eta n/2$ for large $n$, by symmetry. Changing one function entry changes the image size by at most $t$. Indeed, replace the occurrences of this entry one step at a time. At a single step all affected inputs share the same output after the remaining suffix, both before and after the change. The bounded differences inequality \cite{McD} for the $qn$ independent entries now gives \eqref{eq:bigcyc}, with exponent at least $\eta^2 n/(2qt^2)$.

\head{Many cycles}
If there are $\eta n$ or more cycles, at least $\eta n/2$ have length at most $D=\lceil2/\eta\rceil$. Their lifts use at most $kD$ labels each. Each label belongs to at most $k$ distinct lifted cycles since it occurs in just $k$ layers. Greedy selection therefore gives $r'=\lfloor\eta n/(2k^2D)\rfloor$ cycles with disjoint label sets.

There are only finitely many equality patterns on the labels of a lifted short cycle, by its bounded length. A pattern with $u$ labels has at most $n^u$ realizations, each prescribing at least $u$ distinct entries, one per label. Inconsistent prescriptions give zero. For an ordered list of $r'$ disjoint cycles the entries are disjoint too, so the expected number of such lists is at most $C_D^{r'}$ for a constant $C_D$. Divide by $r'!$ to bound the probability, proving \eqref{eq:many}. \fin

\nextpage

\bighead{7.  Finding the first nonzero coefficient}{centering}
To compute the leading term we change the signed count, allowing red and black vertices to occupy the same position and label.

\head{Two determinants for the same functions}
Fix placements of all red names. Impose the prescribed red arrows, discarding inconsistent placements. Let $P_c$ be the matrix with $(x,y)$ entry $\1_{\{f_c(x)=y\}}$, let $J$ have every entry $1/n$, and put $Q_c=P_c-J$. For word $j$ write $P^{(j)},Q^{(j)}$ for the products of the respective matrices in application order. Let $A_j$ be the principal submatrix of $P^{(j)}$ on the complement of the red labels in its first layer. Then
\begin{equation}\label{eq:det}
 \det(1-z_j Q^{(j)})=
 \frac{\prod_{b\in\lambda_j}(1-z_j^b)}{1-z_j}\det(1-z_j A_j).
\end{equation}
Here $1$ in a matrix expression denotes the identity. Indeed the $P_c$ preserve constant vectors, the $Q_c$ kill them, and both induce the same map on the quotient by constants. This is also an instance of Brauer's rank-one shift \cite[Theorem 27]{Brauer}. Since $P_cJ=J$, the centred product equals $P^{(j)}$ minus $J$ times the product of the remaining uncentred factors. The red part of $P^{(j)}$ is closed and acts by the prescribed permutation. Block triangularity gives \eqref{eq:det}.

In the product of the rightmost determinants $\det(1-z_j A_j)$, the principal minor expansion records the usual black cycles, with an extra factor $z_j$ per black point at the first layer of word $j$. A cycle hitting red must stay red. At $z_j=1$ this gives exactly the original signed count for the given red placement.

On the left, expand each principal minor of the product by Cauchy--Binet. In each word choose a black subset in every layer, of common size $m_j$, and bijections between consecutive subsets. Black may now overlap red. A black arrow from $(i,x)$ to $(\sigma i,y)$ contributes
\[
 \1_{\{f_{c(i)}(x)=y\}}-1/n .
\]
The overall sign before these factors is $(-1)^{\#\text{black cycles}}$, because the product of the signs of the bijections is the sign of the return permutation and the determinant contributes $(-1)^{m_j}$. The monomial is $\prod_j z_j^{m_j}$.

\head{Removing single uses}
Multiply the identity by the indicator of the prescribed red arrows, take expectations and sum over red placements. Before expanding the arrow factors on the left, discard any configuration in which an entry $(c,x)$ with $x$ outside the union of red labels occurs just once. This entry is independent of the other factors and has mean zero after centring.

This is the single-use argument of the random matrix moment method. Compare Wigner \cite[p.~553]{Wigner} for symmetric signs and Bordenave and Collins \cite[Proposition 22]{BColl} for centred permutation matrices. Independence here is across rows, never assumed within a row.

Expand the remaining products. Call the indicator choice an ordinary arrow and the choice $-1/n$ a defect. Red arrows are always ordinary. Require all ordinary arrows using the same entry to agree. Let $d$ count distinct ordinary entries plus the number of defects, and let $v$ count the distinct labels used. Up to signs, the expected weight of a labelled configuration is $n^{-d}$. Every label has at least one outgoing contribution, so $e=d-v\ge0$.

\nextpage

\bighead{8.  Cancellation and the leading term}{leading}
\head{Justifying the change of expansion}
At most $e$ labels have outgoing contribution greater than one. Outside the red labels, a label with contribution one must use one ordinary entry at least twice, by the single-use exclusion. Every black occurrence of such a label must encounter a label of contribution greater than one within $l$ steps. Otherwise two positions follow identical ordinary entries for $l$ steps, which is impossible. Here a red label of contribution one also has a forced ordinary entry. Taking preimages in the black permutation gives $v\le H+Kle$.

Consequently at any bounded excess only finitely many patterns of equality of labels occur on either side of \eqref{eq:det}. For each \emph{fixed} tuple of black sizes, expectation and summation over red placements on the left give a polynomial in $1/n$. Choose the $v$ used labels and identify them in increasing order with $[v]$. Each configuration on $[v]$ using every label contributes $\pm\binom{n}{v}n^{-v-e}$. The right side has the same polynomial property by \eqref{eq:excess}, including the fixed polynomial factors in $z_j$. Equality for all sufficiently large $n$ implies equality as polynomials in $1/n$, coefficient by coefficient in the $z_j$.

To be explicit, let $t=1/n$ and let $U_{\boldsymbol m}(t),V_{\boldsymbol m}(t)$ be the polynomials just obtained for the centred and ordinary counts with black sizes $\boldsymbol m$. Switches in \eqref{eq:odd} preserve these sizes. Modulo $t^{s+1}$ we get a polynomial identity
\[
 \sum_{\boldsymbol m}\boldsymbol z^{\boldsymbol m}U_{\boldsymbol m}
 =\left(\prod_j\frac{\prod_{b\in\lambda_j}(1-z_j^b)}{1-z_j}\right)
 \sum_{\boldsymbol m}\boldsymbol z^{\boldsymbol m}V_{\boldsymbol m}.
\]
Both sums have finite support in this quotient because every black size is at most $v$ and terms with $e>s$ vanish there. Thus all evaluations at $\boldsymbol z=\boldsymbol 1$ are justified after truncation. Only the ordinary sum needs the tail bounds of Sections 5--6.

Put $r_j$ equal to the number of parts of $\lambda_j$. To recover $Z_\lambda P_\lambda(n)$ through this order, take the coefficient of $\prod_j(1-z_j)^{r_j-1}$ in the left side expanded at $z_j=1$, and divide by $\prod_j\prod_{b\in\lambda_j} b$, by \eqref{eq:det}.

\head{Each word needs a defect}
Consider an entire named red cycle with no black defect leaving any of its layered vertices. Either it is unused by black or it is copied in full by ordinary black arrows, since all such arrows at red vertices are forced. Bijectivity prevents any other black arrow from entering the copy. Toggling it preserves $v,d$. It supplies a factor $1-z_j^b$ for a red cycle of return length $b$. Toggling does not affect the exclusion because only entries at red labels are changed. Grouping by all these toggles, a word with no defect leaving a red vertex supplies a zero of order at least $r_j$ at $1$. It cannot contribute.

Thus at least one defect per word leaves a red vertex. Each adds one to the excess, since the source already has its ordinary red entry. Only $e=s$ can contribute through the required order. There is then just one defect per word and no other surplus. Each used label has a unique ordinary outgoing entry. Indeed, a label outside red with a sole outgoing defect would have been removed by the single-use exclusion.

The red labels are all distinct across the $H$ named vertices. If two positions shared a label they would have identical periodic futures. At a single position the names were placed injectively. The ordinary map on the red labels is consequently a permutation, and each red label determines a unique position, called its own position.

\nextpage

\bighead{9.  Counting the surviving configurations}{survivors}
\head{No other labels can occur}
A black cycle without a defect follows ordinary entries forever. Each label on it determines its position by the periodic future. A black cycle with a defect must follow ordinary entries from its landing point back to the red vertex where its unique defect starts. Once this path reaches a red label, it stays among red labels. All such labels occur at their own positions, since this is true at the end of the path and the ordinary permutation on red labels follows the positions bijectively.

If a label outside red lies on such a path, its first hitting time of the red labels and the label first hit are determined by the ordinary entries. The position of this first hit is known, so the starting position is determined by going back that many steps. Such a label cannot also occur on a defect-free black cycle, since its ordinary trajectory enters the red permutation. A label on a defect-free cycle outside red never enters red. Thus in every case a label outside red would occur at only one black vertex, violating the single-use exclusion.

\head{One choice of cycle per word}
Fix the red placements, now all distinct. In word $j$ choose the red cycle of return length $b$ that carries the defect. There are $k_j b$ possible starting vertices for it. Its target must be on the same red cycle in the next layer, since the ordinary path from the target has to return to the starting vertex. There are $b$ choices. Each choice gives exactly one black cycle through the defect by following the red arrows back to its source. The negative sign of the cycle cancels the negative sign of the defect.

Every other red cycle of this word is freely copied or omitted. Its factor $1-z_j^{b'}$ supplies $b'$ at first order in $1-z_j$. These $r_j-1$ factors already give the required degree, so we set $z_j=1$ on the defective cycle. After division by the product of the parts, the contribution from choosing the specified cycle is therefore
\[
 \frac{k_j b^2\prod_{\text{other parts }b'}b'}{b\prod_{\text{other parts }b'}b'}
 =k_j b .
\]
Summing over cycles gives $k_j h_j$. The distinct red placements contribute $(n)_H$, the ordinary entries contribute $n^{-H}$, and the defects give a further $n^{-s}$ in absolute value. We obtain
\[
 Z_\lambda P_\lambda(n)=
 \frac{(n)_H}{n^H}\frac{\prod_j k_j h_j}{n^s}+O(n^{-s-1}).
\]
This proves the claimed leading term. The finite truncation argument in Sections 4--6 supplies every higher coefficient and its error estimate, completing Theorems 2 and 4. \fin

The disjoint red cycles in the leading term are closely related to the simple cycles in \cite[Lemma 37]{CR}. The extra choice of a defect in each word arises here from excluding every further cycle. It produces the factor $k_jh_j$.

\head{Example}
For two independent uniform maps $a,b$, the maps $a$, $b$, $a\circ b$ and $a^2\circ b^2$ have probability $8/n^4+O(n^{-5})$ of all giving trees. Since the probability that $a$ and $b$ both give trees is exactly $1/n^2$, the last two events together have probability $8/n^2+O(n^{-3})$ when the inputs are independent uniform rooted Cayley trees.

\nextpage

\bighead{10.  A single sum for AABB}{aabb}
For the word $AABB$ the general count simplifies considerably. The two occurrences of each letter are consecutive, so one can first average the action of a \emph{square} and then compose the two independent averages. Averaging the action of a single letter and squaring the result would use two independent maps.

\head{Signed subsets and a distinguished state}
B\'eal \cite[\S3 and the proof of Proposition 4.1]{Beal} associates to a deterministic automaton a signed action on $m$-subsets. A word acts on such a subset if its image still has size $m$, with sign the sign of the induced bijection in increasing orders. Alternating traces detect the existence of a nonempty subset permuted by a word. This construction belongs to the zeta-function theory of symbolic dynamics. For the general trace representation of cyclic recognizable languages see Berstel and Reutenauer \cite[Theorem 2]{BR}.

Here one state of the subset is distinguished. At a fixed point $x$ of $F$ delete $x$, making arrows into $x$ undefined. The remaining partial map has no cycles exactly when the alternating test for a nonempty invariant subset vanishes. Taking its complement and summing over $x$ yields
\[
 \1_{\{|\cyc(F)|=1\}}=\sum_{x:\,F(x)=x}\ \sum_{\substack{S\ni x\\F(S)=S}}
               (-1)^{|S|-1}\sgn(F|_S).
\]
Indeed for each $x$ the other cycles are independently included or omitted. An included cycle of length $b$ supplies $(-1)^b(-1)^{b-1}=-1$. The mark $x$ is the red loop and the rest of $S$ consists of black cycles. By symmetry of the two maps we may use $F=b^2\circ a^2$.

\head{Averaging over the automaton}
For $1\le m\le n$, use states $(S,x)$ where $S\subseteq[n]$ has size $m$
and $x\in S$. Define a matrix
\[
 K_m((S,x),(T,z))=
 \sum_{\substack{a:[n]\to[n]\\a^2(S)=T,\ a^2(x)=z}}
       \operatorname{sgn}(a^2:S\to T),
\]
with the source and target ordered increasingly. Applying the identity above to $b^2\circ a^2$, and summing first over the intermediate
state $(T,z)$, gives
\[
 T(n)=\sum_{m=1}^n(-1)^{m-1}H_m,\qquad H_m=\operatorname{tr}(K_m^2).
\]
The factorization holds because the sign of a composite is the product of signs through any common ordering of the intermediate state. The first matrix counts choices of $a$ and the second counts choices of $b$. Both count each full function once for the transition it produces.

Here $H_1=n^{2n-2}(n^2+n-1)$. Indeed the transition matrix for $x\mapsto
a^2(x)$ under a uniform map has diagonal $(2n-1)/n^2$ and off-diagonal
$(n-1)/n^2$, by conditioning on $a(x)$. Its eigenvalues are $1$ and
$1/n$ with multiplicities $1$ and $n-1$.

\nextpage
\bighead{Evaluating the signed matrix}{table}
For $m\ge2$ put $d=n-m$, $t=d(d-1)$ and $L=(m-2)!\,n^{d-2}$. Use the following seven entries.
\[
\begin{array}{c|cc}
 & m\ge3 & m=2\\ \hline
 A &(m-1)(2n^2+3dn+t)& 2n^2+2dn+t\\
 B &(m-2)n^2+(m-3)dn-t &-t\\
 C &(m-1)(dn+t)&dn+n+t\\
 D &-t&-n-t\\
 E &2dn+n+t&dn+n+t\\
 F &n((m-3)d-1)/(m-2)&0\\
 G &n+t&2n+t
\end{array}
\]
Then
\begin{align*}
 H_m=\binom nm L^2\big[&
 mA^2+m(m-1)B^2\\
 &+md\big(C^2+2(m-1)D^2+(m-1)E^2+(m-1)(m-2)F^2\big)\\
 &+4\textstyle\binom m2\binom d2 G^2\big].
\end{align*}

\head{Reading the table}
Write $\ell=|S\setminus T|$. To compute the sign in a matrix entry we
may reorder $S,T$ temporarily, provided we use the reverse pair of orders
for the reverse entry. The two sign corrections cancel in the trace.
All the following entries are in units of $L$.
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
\item For $\ell=0$, use the same order on $S,T$. The entry is $A$ for
$x=z$ and $B$ otherwise.
\item For $\ell=1$, write $S=I\cup\{i\}$ and $T=I\cup\{j\}$, with $i,j$
first in their respective orders and $I$ in the same order on both sides.
The entry is $C$ for $(x,z)=(i,j)$, $D$ if precisely one of $x=i$ and
$z=j$ holds, $E$ if $x=z\in I$, and $F$ if $x,z$ are distinct in $I$.
\item For $\ell=2$, the entry vanishes unless $x\in S\setminus T$ and
$z\in T\setminus S$. In this case place the two differences first,
with the marks first among them, and order the intersection identically.
The entry is $G$.
\item For $\ell>2$ the entry vanishes.
\end{itemize}
The reverse entries agree. Counting the choices of $S,T$ and the marks gives the formula for $H_m$.

\head{An example of the multiplicities}
For fixed $S$, there are $md$ ways to choose $T$ with $\ell=1$. The exceptional pair of marks $(i,j)$ contributes $C^2$. Exactly one mark is exceptional in $2(m-1)$ ways. Equal marks in $I$ give $m-1$ choices, and unequal marks in $I$ give $(m-1)(m-2)$. This accounts for the entire middle line of $H_m$. For $\ell=2$ there are $\binom{m}{2}\binom{d}{2}$ choices of $T$ and four contributing pairs of marks.

Each entry in the table will be obtained as a sum of contributions from three possible sizes of the intermediate overlap. When $m=2$ there is no pair of distinct marks in the singleton intersection for $\ell=1$, so $F$ is immaterial. The factor $L$ may contain a negative power of $n$ for $d<2$. The table cancels that power, as is also clear from the following count.
\nextpage

\bighead{11.  Why only seven entries are needed}{entries}
Write $M=a(S)$, $U=a(S\cap M)$, $J=S\cap M$, and $s=m-|J|$. The restrictions of $a$ to the three disjoint source sets must give bijections
\[
 J\to U,\qquad S\setminus M\to M\setminus U,\qquad
 M\setminus S\to T\setminus U.
\]
Here $U\subseteq M\cap T$, $|U|=m-s$, and there are $n^{d-s}$ choices
of unused values. All choices must satisfy $a(x)=y$, $a(y)=z$ for the
intermediate mark $y\in M$. Fixing $y$, two unmarked sources in
$S\setminus M$ can have their images exchanged, reversing only the first
sign. Similarly two sources in $M\setminus S$ other than $y$ can have
their images exchanged. Thus $s\le2$ suffices, and when $s=2$ we need
$x\in S\setminus M$ and $y\in M\setminus S$.

\head{The case $s=0$}
Here $S=M=T$ and $a$ acts by a permutation on $S$. For a uniform
permutation on $h\ge2$ elements, its square fixes a given point with
probability $2/h$ by considering cycles of length one or two. Each
other image has probability $(h-2)/(h(h-1))$. The square has positive sign,
so the contributions to $(A,B)$ are $n^2(2(m-1),m-2)$.

\head{The case $s=2$}
Write $S=J\cup\{x,w\}$ and $M=J\cup\{y,v\}$. Then $a(x)=y\notin U$,
so either $U=J$ or $U=(J\setminus\{p\})\cup\{v\}$ for $p\in J$.
In the latter case $a(w)=p$. Exchange the roles of $p,w$ by setting
$a'(p)=w$, $a'(w)=a(p)$ and leaving all other values unchanged.
This interchanges $p,w$ in $M$ and $J$, preserves $U$, and exactly
swaps the images of $p,w$ in the composite on $S$. Indeed $a(p)\in U$
is neither $p$ nor $w$, and no other first image is $p$ or $w$.
This is a sign-reversing involution preserving both marks.

There remains $U=J$. Now $J\subseteq S\cap T$ avoids both marks, $a$
permutes $J$, and its square there has positive sign. The composite
sends the ordered pair $(x,w)$ to $(z,q)$, where $q$ is the other point
of $T\setminus J$. For each $J$ choose $(y,v)$ outside $S$ in $t$ ways.
The permutation of $J$ and unused values provide the factor $L$.
Thus each $J$ contributes $t$ up to the sign of reordering the two
states as $(x,w,J)$ and $(z,q,J)$. For $\ell=0$ there are $m-1$ choices
with positive sign when $x=z$, and one negative choice otherwise.
For $\ell=1$, $J$ omits one point of $I$. There are $m-1$ positive
choices for $C$, one negative choice for $D$, one positive choice for
$E$, and none for $F$. For $\ell=2$ only $J=S\cap T$ is possible,
giving one positive choice for $G$. The total contribution in table
order is therefore
\[
 t(m-1,-1,m-1,-1,1,0,1).
\]

\head{The case $s=1$, with $U=J$}
Write $S=J\cup\{u\}$, $M=J\cup\{v\}$ and $T=J\cup\{q\}$.
Here $a(u)=v$, $a(v)=q$ and $a$ permutes $J$. There are $d$ choices
of $v$. In the orders $(u,J)$ and $(q,J)$, the composite has positive
sign. For $m\ge3$, using the permutation calculation above on $m-1$
points, the contribution in units of $dn$ is $m-1$ for $x=u,z=q$,
$2$ for $x=z\in J$ and $(m-3)/(m-2)$ for distinct $x,z\in J$.
All other choices give zero. For $\ell=0$ we sum over $u=q\in S$,
and for $\ell=1$ we must have $u=i,q=j$. Hence the contributions are
\[
 dn\left(3(m-1),m-3,m-1,0,2,\frac{m-3}{m-2},0\right).
\]
For $m=2$, $J$ is a singleton and the corresponding vector is
$dn(2,0,1,0,1,0,0)$.

\nextpage

\bighead{12.  The last case in the entry calculation}{telescoping}
\setlength{\parskip}{3pt}\setlength{\abovedisplayskip}{4pt}\setlength{\belowdisplayskip}{4pt}
\head{The case $s=1$ with $U\ne J$}
Keep $S=J\cup\{u\}$ and $M=J\cup\{v\}$, but now write
\[
 J=P\cup\{w\},\qquad U=P\cup\{v\},\qquad T=P\cup\{v,q\}.
\]
Then $a(u)=w$, $a(v)=q$, and $h=a|_J:J\to U$ is any bijection.
Before imposing $a^2(x)=z$, pair each assignment with the one exchanging $u,w$, namely
$a'(w)=u$, $a'(u)=a(w)$, with all other values unchanged.
As before, this swaps only the images of $u,w$ in the composite,
so the pair cancels for $x\in P$. Otherwise choose the representative
$u=x$ of the pair. In the orders $(x,w,P)$ and $(v,q,P)$, this
representative has positive sign. Indeed it does when $h(w)=v$ and
$h$ fixes $P$, and a transposition of images in $h$ changes both
layer signs.

The signed count for the pair, with each map weighted by the indicator that $a^2(x)=z$ and then summed over $h$, is the number with
$h(w)=z$ minus the number with $a(h(w))=z$. For $m\ge3$, in units of
$(m-2)!$, it is
\[
 \begin{array}{c|ccc}
 z&q&v&z\in P\\ \hline
 \text{difference}&-1&0&1/(m-2).
 \end{array}
\]
Indeed the first count is $(m-2)!$ for each point of $U$ and zero
at $q$. In the second count $h(w)=v$ gives $(m-2)!$ choices at $q$. Conditioning on $h(w)\in P$ gives $(m-2)!$ choices at $v$ and
$(m-3)(m-3)!$ at each point of $P$. For $m=2$ the differences are
$-1$ at $q$ and $1$ at $v$, since $h$ is forced. The unused values give a further factor
$n$ when converting these units to $L$.

Since $v\in T\setminus S$, we have $\ell=1$ or $2$. For $\ell=1$,
$v=j$, $q\in I$, $P=I\setminus\{q\}$. Suppose first $m\ge3$.
If $x=i$, summing over $q$ gives zero at every $z$, since for $z\in I$
the sum is $-1+(m-2)/(m-2)$. If $x\in I$ we must have $x=q$,
and the source order requires a transposition. The resulting entries
at $z=x$ and $z\in I\setminus\{x\}$ are $1$ and $-1/(m-2)$, respectively,
before the factor $n$. For $\ell=2$, $P=S\cap T$ and $x\notin T$.
The two choices of $v$ exchange the target order, so the terms at
$z\in P$ cancel. For $z\notin S$ the choice $q=z$ yields $1$ after the
transposition of the target order, and the choice $v=z$ gives zero.
The total contribution is thus
\[
 n\left(0,0,0,0,1,-\frac1{m-2},1\right).
\]
For $m=2$ the same order changes with differences $-1,1$ give
$n(0,0,1,-1,1,0,2)$. Adding all cases proves the table.

\head{Why the pairing is reversible}
In the last case the two exceptional source labels form the unordered pair $S\setminus P$. In the representative they occur in the order $u,w$ with $a(u)=w$, whereas in the partner the order is $w,u$. The image $a(w)$ in the representative lies in $P\cup\{v\}$, hence is outside that pair. All first images from $P$ are outside the pair as well. Consequently only the two composite outputs at $u,w$ are exchanged. This reasoning permits $q$ to coincide with either exceptional source. It also explains why the signed difference must impose the mark condition separately on the two maps.
\nextpage
\bighead{From the trace sum to a single sum}{tel}
We now perform the summation in Section 10. The calculation separates a hypergeometric term into a telescoping difference and a remainder. For the general methods behind such decompositions see Gosper \cite{Gosper} and Abramov and Petkov\v{s}ek \cite{AP}. The certificate here can be checked by substitution alone.

\head{A telescoping certificate}

Let $w_m=(n)_m(m-2)!/n^{2m}$, $P_m=H_m/n^{2n}$, and for $m\ge3$ put
\[
 J_m=\frac{(n-2)(n-1)^2}{n^2(m-2)}
 -\frac{m^3-(3n+1)m^2+(2n^2+4n+2)m-n^3-3n^2-5n+2}{n}.
\]
Write $B_m^\star$ for the expression in square brackets multiplying $\binom nm L^2$ in $H_m$. Dividing by $n^{2n}w_m$ cancels the factorials. Substitution of the seven entries and collection of terms then gives
\[
 \frac{P_m}{w_m}=\frac{B_m^\star}{m(m-1)n^4}=J_m+\frac{(n-m)(m-1)}{n^2}J_{m+1}-D_m.
\]
The middle coefficient is $w_{m+1}/w_m$, with $w_{n+1}=0$. In particular the alternating sum for $m\ge3$ reads
\[
 \sum_{m=3}^n(-1)^{m-1}P_m
    =w_3J_3+\sum_{m=3}^n(-1)^m w_mD_m .
\]
All the intermediate $J$ terms have cancelled. Direct substitution gives
\[
 P_1-P_2+w_3J_3-w_2D_2=\frac{4n^4-16n^3+31n^2-27n+9}{n^5}
\]
for $n\ge 2$, proving \eqref{eq:sum}. For $n=1$ the empty sum gives the correct answer $1$. \fin

\head{The expansion of the probability}

Write $p_n=T(n)/n^{2n}$. The ratio $w_{m+1}/w_m=(n-m)(m-1)/n^2$ is at most $1/4$, and $D_m=O(1)$ uniformly for $2\le m\le n$. For fixed $k\ge1$ the tail from $m=k+1$ is $O_k(n^{-k-1})$. Thus substituting $x=1/n$ in each term gives the asymptotic expansion $p_n\sim f(1/n)$, with
\[
 f(x)=4x-6x^2-14x^3+107x^4-443x^5+2080x^6+\cdots .
\]
In $f(-x)$ the term from $m\ge2$ becomes the polynomial
\[
 g_m(x)=(m-2)!\, x^m\prod_{j=1}^{m-1}(1+jx)
 \left(10+(13+6m)x+(10+9m)x^2+(2+9m)x^3+2mx^4\right).
\]
The coefficients are nonnegative. In particular $[x^k]f(-x)\ge 10(k-2)!$ for $k>5$ just from $m=k$, proving zero radius of convergence.

Even an algebraic relation $Q(n,p_n)=0$ with $Q\in\mathbb C[X,Y]$ nonzero is impossible on any infinite subsequence. Otherwise, after clearing powers of $x$, $Q(1/x,f(x))$ would be formally zero, since a first nonzero term precludes such zeros. This contradicts the non-D-finiteness proved in Section 14, since algebraic series are D-finite \cite[Theorem 2.1]{Stanley}.

\nextpage

\setlength{\parskip}{5pt}\setlength{\abovedisplayskip}{6pt}\setlength{\belowdisplayskip}{6pt}
\bighead{13.  The arithmetic of the AABB count}{arithmetic}
Write $p_n=T(n)/n^{2n}$. Consider the ordinary generating function $Y(z)=\sum_{n\ge1}p_n z^n$. We will show that no nonzero polynomial over $\mathbb C(z)$ vanishes on $Y$ and finitely many of its derivatives.

\head{A prime divides the count exactly once}
For $n\ge4$, multiply \eqref{eq:sum} by $n^{2n}$. The last three terms, in decreasing order of $m$, add up to
\begin{align*}
 &(-1)^n n!(n-4)!
  \left((n-2)(n-3)D_n-(n-3)n^2 D_{n-1}+\frac{n^4}2 D_{n-2}\right)\\
 &\hspace{28mm}=(-1)^n n!(n-4)!\,\frac{4n^4+11n^2-2n+20}{2}.
\end{align*}
At a prime $n=p\ge7$ every earlier term is divisible by $p^2$, since $2p-2m-4\ge2$ for $m\le p-3$ and the initial polynomial has the factor $p^{2p-5}$. Wilson's theorem gives $(p-1)!\equiv-1$ and $(p-4)!\equiv 1/6$ modulo $p$. Consequently
\[
 T(p)/p\equiv -10(p-1)!(p-4)!\equiv 5/3\pmod p .
\]
The reduced denominator of $T(p)/p^{2p}$ is $p^{2p-1}$.  For a first consequence, a linear recurrence $\sum_{j=0}^r c_j(n)p_{n-j}=0$ with integer polynomials and $c_0\ne0$ would force $p^{2p-1}\mid c_0(p)$ for every sufficiently large prime $p$, since the earlier terms have denominators prime to $p$.

\head{A coefficient argument of Hurwitz}
The same obstruction survives nonlinear differential equations. We adapt Hurwitz's argument \cite[p.~329, (8) and p.~330, note 1]{Hur}, retaining the multiplicity of a new prime in a denominator. For the indicial polynomial of the linearization and the work of Mahler and of Sibuya and Sperber, see Krattenthaler and Rivoal \cite[\S\S1 and 2.1]{KR}.

Put $\theta=z\,d/dz$. Ordinary and Euler derivatives are related by an invertible triangular change over $\mathbb C(z)$. If a relation exists, clear denominators and choose a nonzero polynomial $Q(z,X_0,\ldots,X_r)$ of least total degree in the $X_i$ with $Q(z,Y,\theta Y,\ldots,\theta^rY)=0$. We can take integer coefficients. On a fixed finite monomial support the constraints are rational linear equations, and a finite subset spans their row space.

Set $R_i=(\partial Q/\partial X_i)(z,Y,\ldots,\theta^rY)$. At least one $R_i$ is nonzero by minimality in characteristic zero. Put $h=\min_i\operatorname{ord}_0 R_i$ and $M(X)=\sum_i([z^h]R_i)X^i\ne0$. For a prime $p>h$ put $U=\sum_{n<p}p_n z^n$. Taylor expansion at $(Y,\ldots,\theta^rY)$ gives
\[
 [z^{p+h}]Q(z,U,\ldots,\theta^r U)=-M(p)\,p_p.
\]
Indeed the quadratic and higher terms have order at least $2p$, and $\theta^i(U-Y)$ begins with $-p^i p_p z^p$. The left side has denominator prime to $p$. Clearing a fixed common denominator of $M$ now yields a nonzero integer polynomial whose value at $p$ is divisible by $p^{2p-1}$ for every large prime. Polynomial growth makes this impossible. \fin

\nextpage

\bighead{14.  The Borel radius of the AABB expansion}{borel}
We turn from the generating function $Y$ to the formal expansion $f$ of $p_n$. Write $a_k=[x^k]f(-x)$ and $\mathcal B(z)=\sum_{k\ge0}a_k z^k/k!$. The exact radius of convergence of this Borel transform is
\[
 R=\sqrt5-1-\log\frac{1+\sqrt5}{2}.
\]
Thus $\limsup_k (|a_k|/k!)^{1/k}=1/R$. We use this to rule out D-finiteness of $f$.

\head{Upper bound on coefficients}
Put $y=(\sqrt5-1)/2$, so $y(1+y)=1$ and $R=2y-\log(1+y)>0$. Write $g_{m,k}=[x^k]g_m(x)$. By Stirling's formula and a Riemann sum,
\begin{align*}
 \log g_m(y/m)
 &=m\left(\log y-1+\int_0^1\log(1+yu)\,du\right)+O(\log m)\\
 &=-mR/y+O(\log m).
\end{align*}
Nonnegativity now gives
\[
 \frac{g_{m,k}R^k}{k!}
 \le g_m(y/m)\frac{(mR/y)^k}{k!}
 \le g_m(y/m)\exp(mR/y)=m^{O(1)}.
\]
Only $m\le k$ contribute, so $\mathcal B$ has radius at least $R$.

\head{Matching lower bound along a subsequence}
Use Khinchin's coefficient weighting as developed by Rosenbloom \cite{Khin,Ros} for power series with nonnegative coefficients. The maximal-term argument via Chebyshev is also classical \cite[pp.~852--854]{Canton}. Here the polynomial varies with $m$. Take $\PP(X_m=k)=g_{m,k}(y/m)^k/g_m(y/m)$. The product formula shows that $X_m$ is a sum of the constant $m$, independent Bernoulli variables with parameters $jy/(m+jy)$ for $1\le j\le m-1$, and a further independent variable in $\{0,1,2,3,4\}$. Consequently the variance is $O(m)$, and
\[
 \E X_m=m\left(1+\int_0^1\frac{yu}{1+yu}\,du\right)+O(1)
             =mR/y+O(1).
\]
By Chebyshev's inequality some $k=mR/y+O(\sqrt m)$ has mass at least $c/\sqrt m$ for an absolute $c>0$. For this $k$, Stirling's formula gives
\[
 \log\frac{g_{m,k}R^k}{k!}
 =-mR/y+k\big(1+\log(mR/(yk))\big)+O(\log m)=O(\log m).
\]
Since $a_k\ge g_{m,k}$ for $k>5$, this proves the claimed radius.

\head{Why the radius rules out D-finiteness}
By Hermite--Lindemann \cite{Lind,Wald}, $R$ is transcendental. If $f$ were D-finite, its rational coefficients would satisfy a polynomial recurrence over $\mathbb Q$ by \cite[Theorem 1.5]{Stanley} and rational linear algebra. Multiplication by $(-1)^k/k!$ preserves this property by clearing factorial ratios. Thus $\mathcal B$ would satisfy a linear differential equation over $\mathbb Q[z]$. A solution of finite positive convergence radius has a singularity on its convergence circle, necessarily a zero of the leading polynomial. The modulus of any algebraic number is algebraic, contradicting the value of $R$. Compare the same singularity criterion in Albenque, Fusy and Salvy \cite[Remark 5]{AFS}. This completes Theorem 3. \fin

\nextpage

\bighead{15.  Checks and a question}{checks}
For $AABB$ and $n=4$, grouping by the common active size $m$ in \eqref{eq:exact} gives
\[
 77\,824-43\,584+6\,480-768=39\,952 .
\]
The four signed terms agree separately with the traces in Section 10. A direct test independent of the cycle expansions is to check whether $F^{n-1}$ is constant. This works because every orbit reaches the cyclic set within $n-1$ steps, and the restriction to the cyclic set is bijective.

\begin{center}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}crrrr@{}}
\toprule
$n$ & Map pairs & Formula \eqref{eq:exact} & Single sum \eqref{eq:sum} & Direct count\\
\midrule
1 & 1 & 1 & 1 & 1\\
2 & 16 & 12 & 12 & 12\\
3 & 729 & 501 & 501 & 501\\
4 & 65\,536 & 39\,952 & 39\,952 & 39\,952\\
5 & 9\,765\,625 & 5\,288\,025 & 5\,288\,025 & 5\,288\,025\\
\bottomrule
\end{tabular}
\end{center}
The accompanying \textsf{word\_trees.py} implements the type count and direct comparison. It also checks joint distributions. For example, at $n=3$ there are $81$ ordered pairs of rooted Cayley trees. Of these, $57$ have $a\circ b$ a tree and $24$ have $a\circ b$ with two cyclic points.

The script \textsf{aabb\_checks.py} computes the signed matrix directly from all functions through $n=6$, verifies the rational identities in Sections 12 and 13 symbolically, and checks the trace count against the single sum through $n=35$. These tests are independent checks on the derivation.

\head{Which words have rational probabilities?}
For a fixed word with a singleton letter, Ferudun's finite exploration \cite{Fer} gives a polynomial in $1/n$ for all sufficiently large $n$. The same holds for powers and rotations of these words. Section 13 gives an obstruction for $AABB$. Does every primitive word without a singleton letter have a tree probability that fails to be a rational function of $n$?

\head{Scope and provenance}
The fixed-list hypothesis is essential to the estimates as proved. Neither uniformity in a growing word length nor a general answer to the separate total-variation question in \cite{OW} is claimed. The mathematical proofs do not require the supplied computation. The examples test implementations, the entries of the signed matrix and the algebraic simplification.

The problem was selected from Chapuy's public formulation. The manuscript and programs were generated with ChatGPT in response to a request to resolve the counting question and seek extensions. The named works are credited for their results and methods. Where the text says \emph{compare}, it records a mathematical parallel found during the literature review. It implies neither that the earlier work proves the present claim nor that its authors have checked this draft.

The source package includes the complete \LaTeX{} manuscript, the two verification programs, recorded output and a short reading guide for a team wishing to check the arguments independently.

\nextpage
\phantomsection\pdfbookmark[1]{References}{bib}
\begingroup
\small
\renewcommand{\refname}{\color{ink}References}
\setlength{\parskip}{1pt}

\endgroup

\end{document}